\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Entropic self-transport, Gaussian observations and the Pinsker factor},pdfauthor={Yan Ru Pei},pdfkeywords={entropic optimal transport, Gaussian channel, mutual information, Pinsker factor, stationary random fields, Edwards-Anderson model}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\J}{\mathcal J}
\newcommand{\Pii}{\mathcal P}
\newcommand{\G}{\mathcal G}
\newcommand{\law}{\mathcal L}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\KL}{KL}

\newtheorem{theorem}{Theorem}

\title{\bfseries Entropic self-transport, Gaussian observations\\and the Pinsker factor}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25129171}}
\begin{document}
\maketitle
\begin{abstract}
We compare two ways to measure the information in a random vector. The first minimizes mutual information plus a quadratic cost over couplings of the law with itself. At cost coefficient $h/2$, this minimum lies between the mutual information of a Gaussian channel at signal-to-noise ratio $2h$ and twice the mutual information at $h$. Both bounds are strict for every nonconstant square-integrable input and $h>0$. The constants are sharp. The proof varies the transport parameter while the input law evolves by Gaussian observation. For stationary random fields, we show that an independent observation channel that distinguishes input distributions preserves the relative Pinsker factor. In a Gaussian channel this factor is exactly the information retained at arbitrarily small positive signal strength. Its squared prediction norm gives the initial slope of both the transport gain and twice the output relative entropy per site. For the Edwards--Anderson model we compute this slope from exterior spins and transfer the limits to free boxes.
\end{abstract}

\section{Introduction}

Let $X$ have law $p$ on $\R^n$ with $\E|X|^2<\infty$, and let $G$ be an independent standard Gaussian vector with law $\gamma$. Use natural logarithms. Write $I(U;V)$ for the relative entropy of the joint law of U and V with respect to the product of their marginals, with value infinity in the absence of absolute continuity. For $h\ge0$ write
\[
 I_p(h)=I(X;\sqrt h\,X+G),\qquad
 D_p(h)=\KL(\law(\sqrt h\,X+G)\Vert\gamma).
\]
A different experiment seeks a second vector with the same law as the first. Over all couplings $\pi$ of $p$ with itself set
\begin{align}
 R_p(h)&=\inf_\pi\left\{ I_\pi(X;X')+\frac h2 \E_\pi|X-X'|^2\right\},\label{cost}\\
 T_p(h)&=\sup_\pi\left\{ h\E_\pi X\cdot X'-I_\pi(X;X')\right\} .
 \label{gain}
\end{align}
The information penalty in these two formulas is $\KL(\pi\Vert p\otimes p)$. The function $T_p$ measures the gain from rewarding agreement while keeping both marginals fixed.

\begin{theorem}\label{bracket}
For every such input and $h\ge0$,
\begin{align}
 2D_p(h)&\le T_p(h)\le D_p(2h),\label{sand}\\
 I_p(2h)&\le R_p(h)\le 2I_p(h).\label{mi}
\end{align}
All inequalities are strict for $h>0$ if the input is nonconstant. Neither the multiplier on the left of \eqref{sand} nor the scale in its upper bound can be improved, even for centered two-point laws on the line.
\end{theorem}

Indeed $R_p(h)+T_p(h)=h\E|X|^2$, and $I_p(h)+D_p(h)=h\E|X|^2/2$ by the chain rule for divergence against $p\otimes\gamma$. Thus the two comparisons are equivalent. The proof for finite laws gives exact formulas for both differences. The two signs come from the same positive Markov operator at two different speeds of interpolation.

Our second question concerns stationary signals on $\Z^d$. At fixed volume the initial slope of $T_p$ is the squared norm of the mean. Taking volume first can change that answer. For instance, repeat a single fair sign throughout the lattice. In every finite block the slope at zero is zero. At each fixed positive strength the full set of independent Gaussian reports reveals the sign by averaging. Taking volume first therefore gives slope one for the limiting gain per site. We allow the observer to know a stationary environment. The relevant factor consists of the events whose translates have zero entropy per site given the environment. This is the relative Pinsker factor. Theorem~\ref{preserve} proves that a channel which distinguishes finite input distributions preserves that factor. The observer can recover every event in the factor, even when individual input symbols remain uncertain. Theorem~\ref{slope} identifies the factor from Gaussian reports at vanishing strength and computes the common slope in \eqref{sand} after normalization. Section~\ref{ea} treats a spin system for which free boxes are generally different from restrictions of a stationary law.

\paragraph{Related work.}
The constrained coupling in \eqref{cost} appears in rate-distortion theory with a prescribed output law. See Wagner \cite[Proposition~1]{wagner} for the Gaussian case with perfect realism. Mena and Niles-Weed \cite[Proposition~4]{mena} relate the entropy of a smoothed law to transport between the original and smoothed laws. Zou, Chen, \"Ozg\"ur and Wang \cite[(14), Proposition~6]{zou} study the same self-coupling objective as \eqref{gain} with a matrix reward. Their lower bound uses the Gaussian value and a smoothed divergence from a covariance-matched Gaussian. Here we compare with the divergence from pure noise at two specified strengths. Our derivative of the scaling potential on finite supports is the diagonal variation in Lavenant et al.\ \cite[Proposition~3.14, (20)]{ll}. The Gaussian information derivative is the identity of Guo, Shamai and Verd\'u \cite{gsv}.

For stationary finite-alphabet processes, O'Connor, Nobel and McGoff \cite[Proposition~5.1]{onm} identify a block limit for entropy-regularized transport. The link between entropy-additive joinings and relative Pinsker factors is treated by Glasner, Thouvenot and Weiss \cite[Theorem~6]{gtw} and Danilenko \cite{dan}. Furstenberg \cite[Theorem~I.5 and Proposition~I.8]{fur} gives an earlier perfect filtering result for zero-entropy sequences with independent noise under disjointness hypotheses. See also Furstenberg, Peres and Weiss \cite{fpw}. Venkat et al.\ \cite{venkat} relate Gaussian information and estimation rates in continuous time. We give a direct argument for the equality of two factors on the actual input-output space. For Gibbs fields, Shriver \cite[Theorem~B]{shriver} studies maximal-entropy joinings. Our application compares the conditional transport and observation functionals with a common disorder realization. We use the stationary law of \cite{stationary}. The Gaussian bond observation in dimension two and its site-overlap test are from \cite{mixing}.

\section{A moving input law}

\subsection{Variation of the optimal coupling}

First suppose $p$ has positive masses $p_i$ on distinct points $x_i$, $1\le i\le N$. At parameter $s\ge0$ the maximizer in \eqref{gain} exists by compactness and is unique by strict concavity. Every entry is positive, since otherwise mixing with a small amount of $p\otimes p$ gives infinite positive directional derivative at zero. Lagrange multipliers for the marginal constraints and symmetry therefore give
\begin{equation}\label{optimizer}
 \pi_{ij}=p_i p_j a_i a_j\exp(s x_i\cdot x_j),\qquad
 a_i\sum_j p_j a_j\exp(s x_i\cdot x_j)=1
\end{equation}
for positive $a_i$. Indeed symmetry makes the row and column scaling factors proportional, so one may take them equal.

The matrix $K_{ij}=\pi_{ij}/p_i$ is stochastic and self-adjoint on $L^2(p)$. It is positive semidefinite since the exponential kernel is a sum of positive multiples of Gram matrices of tensor powers. For $s>0$ it is positive definite. A vector in the null space of the exponential Gram matrix would annihilate the values of every polynomial on the support, and polynomials interpolate arbitrary values there. All eigenvalues are at most one by conditional Jensen. Only constants have eigenvalue one since every transition is positive.

Use the log of the second equation of \eqref{optimizer}. Its Jacobian in $\log a$ is $\mathrm{Id}+K$, which is invertible. Thus the solution is smooth locally, including at $s=0$ from the right. Under a mass variation $dp_i=p_i u_i$ with $\sum_i p_i u_i=0$,
\[
 d\log a=-(\mathrm{Id}+K)^{-1}Ku .
\]
The mean of this vector under $p$ is zero. Since $T_p(s)=-2\sum_i p_i\log a_i$, the first derivative in the mass direction is $-2\sum_i dp_i\log a_i$. A second derivative on the straight line of masses, and differentiation in $s$ at the optimizer, give
\begin{align}
 \nabla_p^2 T_p(s)[pu,pu]&=2\langle u,K(\mathrm{Id}+K)^{-1}u\rangle_p,\label{hess}\\
 \partial_s T_p(s)&=\sum_{\ell=1}^n\langle x^\ell,Kx^\ell\rangle_p .\label{reward}
\end{align}
Here $x^\ell$ denotes the $\ell$th coordinate function. For \eqref{reward}, the derivative of the optimizer has zero row and column sums, so its contribution vanishes by stationarity of the objective on that tangent space. We also use the inner product notation for vector functions, summing over coordinates.

\subsection{Observation and interpolation}

Let $Y_t=tX+B_t$ for a standard Brownian motion independent of $X$. The posterior given the reports through time t is
\[
 p_t(i)=\frac{p_i\exp(x_i\cdot Y_t-t|x_i|^2/2)}{Z_t},
 \qquad Z_t=\sum_i p_i\exp(x_i\cdot Y_t-t|x_i|^2/2).
\]
This follows by the Gaussian density formula, since the Brownian bridge conditional on the endpoint contributes no further information. Write $m_t=\sum_i p_t(i)x_i$. In the report filtration $W_t=Y_t-\int_0^t m_v\,dv$ is Brownian motion. Indeed it is a continuous martingale by conditioning the increments and using the tower property for $m_v$. Its quadratic covariations are those of $B$. It\^o's formula gives
\[
 dp_t(i)=p_t(i)(x_i-m_t)\cdot dW_t,\qquad
 d\log Z_t=m_t\cdot dW_t+\tfrac12|m_t|^2dt .
\]
For $t>0$, $Z_t$ is the likelihood ratio of the observed endpoint to the pure Brownian endpoint. Consequently
\begin{equation}\label{information}
 D_p(h)=\tfrac12\int_0^h\E|m_t|^2\,dt .
\end{equation}

Set $s=h-ct$ for $0\le t\le h/c$ and $c>0$. At each time let $K$ be the optimizer's Markov matrix for $(p_t,s)$ and put $f_t=x-m_t$. By \eqref{hess} and \eqref{reward} the drift of $T_{p_t}(s)$ is
\[
 -c|m_t|^2+
 \left\langle f_t,\big[K(\mathrm{Id}+K)^{-1}-cK\big] f_t\right\rangle_{p_t}.
\]
Stop first when any mass falls below $\epsilon$. On the stopped compact region the derivatives are bounded. On the full interval the drift is bounded by a constant depending only on c and $\max_i|x_i|^2$, and $0\le T_{p_t}(s)\le h\max_i|x_i|^2$. Each path of masses has a strictly positive minimum there almost surely. Dominated convergence thus allows removal of the stopping time.

At the terminal time $T_{p_t}(0)=0$. Taking $c=1$ and $c=1/2$ respectively gives
\begin{align}
 T_p(h)-2D_p(h)
 &=\int_0^h\E\langle f_t,K^2(\mathrm{Id}+K)^{-1} f_t\rangle_{p_t}\,dt,\label{lower}\\
 D_p(2h)-T_p(h)
 &=\frac12\int_0^{2h}\E\langle f_t,K(\mathrm{Id}-K)(\mathrm{Id}+K)^{-1} f_t\rangle_{p_t}\,dt .
 \label{upper}
\end{align}
Both integrands are nonnegative and strictly positive at interior times for a nonconstant finite input, by the spectrum established above.

\subsection{General inputs and strictness}

For fixed h both $T_p(h)$ and $D_p(h)$ are continuous under convergence in quadratic Wasserstein distance $W_2$. For T use a coupling from p to another law $p'$ and apply its transition kernel independently to the two coordinates of a trial coupling in \eqref{gain}. Mutual information cannot increase. Cauchy--Schwarz and the reverse construction give
\begin{equation}\label{glue}
 |T_p(h)-T_{p'}(h)|\le h W_2(p,p')(\|X\|_2+\|X'\|_2),
\end{equation}
where here $X'$ has law $p'$. For D the convolved densities converge uniformly on compact sets by boundedness and equicontinuity of Gaussian translates. Tightness gives a common ball containing at least half of each input law. The densities are consequently bounded below by $a\exp(-b|y|^2)$ for constants $a,b>0$ and above by the maximum of the Gaussian density. The absolute log likelihood ratio is bounded by $C(1+|y|^2)$. The convolved second moments are uniformly integrable, proving the assertion. This argument also proves continuity on the faces of a fixed finite simplex. Approximation by finite quantizers now gives the weak inequalities in Theorem~\ref{bracket}.

We record that \eqref{information} passes to the same limit. At fixed $t>0$ couple the quantizers $X_j$ so that $X_j\to X$ almost surely and in $L^2$, using the same Brownian motion throughout. The random posterior laws converge almost surely in $W_2$. Indeed at $Y_t^{(j)}\to Y_t$ the likelihood kernel $\exp(x\cdot y-t|x|^2/2)$ and its products with $|x|^2$ have uniformly vanishing tails in x for y in compact sets. The normalizer has a positive limit. This gives weak convergence and convergence of second moments. The squared posterior means are uniformly integrable by conditional Jensen and uniform integrability of $|X_j|^2$. Their expectations are bounded uniformly in t by $\sup_j\E|X_j|^2$. This proves \eqref{information} for all the inputs considered here.

For strictness it remains to prevent loss of either remainder in approximation. Fix $s>0$ and consider any sequence of finite laws tending in $W_2$ to a nonconstant law. Use notation $p,K$ for a member of this sequence and its optimizer at s. Put
\[
 f=x-\E_p x,\quad v=\langle f,f\rangle_p,\quad g=Kf,\quad r=\langle f,g\rangle_p .
\]
The variances v have a positive finite limit. At the optimizer and by the lower inequality for the centered input,
\[
 r\ge T_{\law(f)}(s)/s\ge 2D_{\law(f)}(s)/s .
\]
The last quantity has positive limit by continuity, since the limiting Gaussian convolution has covariance different from that of pure noise. The form in \eqref{lower} is at least $\|g\|_{L^2(p)}^2/2\ge r^2/(2v)$.

The form in \eqref{upper}, including its factor $1/2$, is at least
\[
 \tfrac14\langle g,(\mathrm{Id}-K)g\rangle_p
 =\tfrac18\E_\pi|g(X)-g(X')|^2 ,
\]
by the scalar inequality $\lambda/(2(1+\lambda))\ge\lambda^2/4$ on $[0,1]$. Since K is positive semidefinite and fixes constants, $\pi_{ii}\ge p_i^2$ by testing the indicator of i. Equation~\eqref{optimizer} gives
\[
 \pi_{ij}=\sqrt{\pi_{ii}\pi_{jj}}\exp(-s|x_i-x_j|^2/2)
 \ge p_i p_j\exp(-s|x_i-x_j|^2/2).
\]
Under the product law the mean of $(X-X')\cdot(g(X)-g(X'))$ is $2r$. Restricting both points to a sufficiently large fixed ball loses uniformly little by Cauchy--Schwarz, uniform integrability of $|X-X'|^2$ and the bound $\E_{p\otimes p}|g(X)-g(X')|^2\le2v$. By another Cauchy--Schwarz the mean squared difference of g on that event is bounded away from zero for all large indices. On the event the displayed exponential has a fixed positive lower bound. This proves a positive lower limit for the second form too.

Apply these two estimates to the converging posterior laws at each interior time of the respective integral. The limiting posterior is equivalent to the original nonconstant law. Fatou's lemma in time and probability now gives strictness for both bounds whenever $h>0$.

\subsection{Sharp constants}

For a fair sign, $T_p(h)=\log\cosh h$ since the exponential tilt of the product law already preserves both marginals. The posterior mean is $\tanh(Y_t)$, with $\E\tanh^2(Y_t)\sim t$ as $t\downarrow0$ by using $Y_t$ in law as $tX+\sqrt t\,G$ and dominated convergence. Thus $D_p(h)\sim h^2/4$ and $T_p(h)\sim h^2/2$.

For the upper scale use a Bernoulli input of mean $\epsilon$, put $L=\log(1/\epsilon)$ and take $h=cL$ with fixed $c>1$. The identical-copy coupling gives $T_p(h)\ge(c-1-o(1))\epsilon L$. For fixed $b>0$,
\[
 D_p(bh)\le\epsilon\left[(bc/2-1)_+ L+O(\sqrt L+1)\right].
\]
Indeed on input zero the expected log likelihood ratio is at most zero by Jensen. On input one the log likelihood ratio is
$\log(1-\epsilon+\epsilon\exp(bh/2+\sqrt{bh}\,G))$, bounded by $\log 2$ plus the positive part of $-L+bh/2+\sqrt{bh}\,G$. Centering subtracts $h\epsilon^2$ from $T_p(h)$ and $bh\epsilon^2/2$ from $D_p(bh)$, by translation in the two definitions. Hence every $b<2$ with $b>0$ fails for small enough $\epsilon$. This completes the proof of Theorem~\ref{bracket}.

\section{Zero entropy and independent observations}

Let $(J,X)$ be jointly stationary on $\Z^d$, $d\ge1$, with standard Borel coordinate spaces. The whole environment $\J=\sigma(J)$ is available. All fields are completed and all equalities of fields are modulo null sets. We make no ergodicity or entropy assumption on J. Use cubes $\Lambda_L=\{1,\ldots,L\}^d$, of volume $V_L=L^d$. For a finite-valued variable U on a stationary system write $U_i$ for its translates. Its relative entropy rate here means
\[
 \lim_{L\to\infty} V_L^{-1} H(U_{\Lambda_L}\mid\J),
\]
where H is Shannon entropy. The limit exists by subadditivity and tiling large cubes with fixed smaller cubes, bounding the cost of leftover sites by their number times the log of the alphabet size.

Write $\Pii(X\mid J)$ for the events in $\sigma(J,X)$ whose indicators have rate zero. These form a translation-invariant sigma field containing $\J$. Indeed joint rates of finite lists are bounded by the sum of the individual rates. The class of events of rate zero is closed under convergence in probability of their indicators, since changing an indicator with probability $\delta$ changes its block entropy per site by at most the binary entropy of $\delta$, by the chain rule. This proves the assertion by finite unions and approximation. This field is the relative Pinsker factor. More generally, a field generated by $\J$ and countably many finite variables of rate zero contains only events of rate zero.

An observation channel draws $Y_i$ independently given $(J,X)$ with law $K(X_i,\cdot)$ for a fixed probability kernel K. Say the channel determines finite input laws if for every finite A the map $\mu\mapsto\mu K^{\otimes A}$ on laws of input blocks is injective. This also gives injectivity on finite signed measures by splitting into positive and negative parts and comparing masses. For additive Gaussian noise at any positive signal strength it follows from the nonvanishing Gaussian characteristic function. For a finite alphabet it holds when the rows of the channel are linearly independent.

\begin{theorem}\label{preserve}
For an independent observation channel,
\[
 \Pii(Y\mid J)=\Pii(X\mid J)\cap\sigma(J,Y).
\]
If the channel determines finite input laws, then on the same probability space
\[
 \Pii(Y\mid J)=\Pii(X\mid J).
\]
\end{theorem}

\begin{proof}
We use two elementary facts. First, on any jointly stationary extension, for a binary variable U of zero rate given J and any other field Z, the projection $\E[U\mid J,Z]$ is measurable with respect to $\Pii(Z\mid J)$. To prove it, take countably many conditionally independent copies of the entire translated U process given $(J,Z)$. The extension is stationary by equivariance of the conditional law. Each copy still has zero rate given J. By the conditional strong law their average at the origin tends to the projection. Thus all its level events have rate zero on this extension. They are functions of $(J,Z)$, so their rates are the same on the original space.

Second, a binary U in $\Pii(Y\mid J)$ is measurable given $(J,X)$. For any finite block A, pack translates of A inside $\Lambda_L$ with positive asymptotic lower density, using a fixed grid with origins also in $\Lambda_L$. By conditional independence of the report blocks,
\[
 H(U_{\Lambda_L}\mid J,X)
 \ge I(U_{\Lambda_L};Y_{\Lambda_L}\mid J,X)
 \ge \sum_{i\text{ in the packing}} I(U_i;Y_{i+A}\mid J,X).
\]
The second inequality follows by the chain rule, adding previously exposed independent blocks to the first information argument and then dropping all but $U_i$. The left side divided by volume tends to zero, so each identical information term is zero. Increasing A to the whole lattice shows that U is conditionally independent of Y given $(J,X)$. Since U is known from $(J,Y)$, this proves the second fact. It implies the first displayed equality of the theorem, the other inclusion being immediate from the rate definition.

Now let U be an indicator in $\Pii(X\mid J)$ and put $V=\E[U\mid J,Y]$. The first fact makes V measurable in $\Pii(Y\mid J)$ and the second makes it measurable given $(J,X)$. For every finite A and almost every J, the signed measure
\[
 \mu_J(dx)=\E[(U-V)1_{\{X_A\in dx\}}\mid J]
\]
is mapped to zero by $K^{\otimes A}$, since $U-V$ is orthogonal to functions of $(J,Y)$. A countable determining class suffices here. Injectivity implies $\E[U-V\mid J,X_A]=0$. Increasing A gives $U=V$, as required.
\end{proof}

\section{The weak-signal limit}

Now take vector coordinates $X_i\in\R^m$, $\E|X_0|^2<\infty$. Observe $Y_i(t)=tX_i+B_i(t)$ with independent standard Brownian motions independent of $(J,X)$. For $t>0$ let
\[
 \mathcal H_t=\sigma(J,Y_i(s):i\in\Z^d,\ 0\le s\le t),\qquad
 M(t)=\E|\E[X_0\mid\mathcal H_t]|^2.
\]
The endpoint at t together with J gives the same predictor, by independence of the Brownian bridges. Equivalently the reports can be written as $\sqrt t\,X_i+G_i$ with independent standard Gaussian noise.

For a finite A write $p_A=\law(X_A\mid J)$. Define $\mathcal D(h)$ and $\mathcal T(h)$ by taking the limits of $\E D_{p_{\Lambda_L}}(h)/V_L$ and $\E T_{p_{\Lambda_L}}(h)/V_L$, respectively. Define
\[
 q_{\rm P}=\E|\E[X_0\mid\Pii(X\mid J)]|^2 .
\]

\begin{theorem}\label{slope}
We have
\begin{equation}\label{germ}
 \bigcap_{t>0}\mathcal H_t=\Pii(X\mid J),\qquad
 M(0+)=q_{\rm P}.
\end{equation}
Both limits defining $\mathcal D,\mathcal T$ exist at each $h\ge0$, and
\begin{align}
 2\mathcal D(h)&=\int_0^h M(t)\,dt,\label{area}\\
 \lim_{h\downarrow0}\frac{\mathcal T(h)}h
 &=\lim_{h\downarrow0}\frac{2\mathcal D(h)}h=q_{\rm P}.
 \label{slopelimit}
\end{align}
\end{theorem}

\begin{proof}
By Theorem~\ref{preserve}, $\Pii(X\mid J)$ is contained in each report field. For the reverse inclusion let U be an indicator in the intersection. It is measurable given $(J,X)$. Indeed adjoining $X$ to $\mathcal H_{2^{-k}}$ gives the field of $(J,X)$ and the Brownian paths up to $2^{-k}$. The Brownian increment paths on disjoint dyadic intervals are independent and independent of $(J,X)$. The initial paths are recovered from these increments by continuity at zero. Conditioning a function of $(J,X)$ and finitely many increment intervals on the decreasing fields thus leaves only its conditional mean given $(J,X)$ for all large k. Approximation proves the assertion.

Fix t and let $A_L$ be the enlargement of $\Lambda_L$ by a fixed radius R in sup norm. With $Y_{A_L}[0,t]$ denoting the report paths in that block,
\begin{align*}
 H(U_{\Lambda_L}\mid\J)
 &\le I(X_{A_L};Y_{A_L}[0,t]\mid J)
   + V_L H(U\mid J,Y_{[-R,R]^d}[0,t])\\
 &\le |A_L|\tfrac t2\E|X_0|^2
   + V_L H(U\mid J,Y_{[-R,R]^d}[0,t]).
\end{align*}
The first bound uses data processing and subadditivity of conditional entropy. The paths depend on U only through the local input when J is given. The second uses the endpoint likelihood and the Gaussian divergence bound on information. Divide by $V_L$, send L to infinity and then R to infinity. The last conditional entropy tends to zero by measurability in $\mathcal H_t$. Now let t decrease to zero. This proves the field equality and the predictor limit follows by reverse martingale convergence.

Apply \eqref{information} to each block law given J and integrate. For fixed $t>0$ the per-site sum of squared predictor norms in a cube converges to $M(t)$. The full observation gives an upper bound. Away from the boundary the reports in a fixed radius give a lower bound tending to the same value as the radius grows, by martingale convergence. The fraction near the boundary vanishes for every fixed radius. The per-site sum is bounded by $\E|X_0|^2$, proving existence and \eqref{area} by dominated convergence.

For finite alphabets put $S_A=\E T_{p_A}(h)+2H(X_A\mid J)$. The entropy identity for mutual information writes this as the expected supremum, given J, of the reward plus the joint entropy of the coupling. This is subadditive over disjoint blocks by restricting the coupling and using subadditivity of entropy. These quantities are stationary, nonnegative and bounded by a constant times the block size. The same tiling argument as for entropy proves existence of the limit for T. For general inputs, replace every coordinate by the same finite quantizer with arbitrarily small mean squared error. By \eqref{glue}, coupling each block with its quantization conditionally on J and using Cauchy--Schwarz, the per-site error is bounded by
\[
 h\|X_0-\widehat X_0\|_2(\|X_0\|_2+\|\widehat X_0\|_2)
\]
uniformly in L. This gives existence in general. Finally Theorem~\ref{bracket} passes to the limits, so \eqref{area} and \eqref{germ} give \eqref{slopelimit}.
\end{proof}

\section{Exterior spins and free boxes}\label{ea}

\subsection{The relative tail of a Markov field}

For a stationary pair $(J,S)$ with S a finite-alphabet field, put
\[
 \G=\bigcap_{R\ge1}\sigma(J,S_{\left([-R,R]^d\right)^c}),
\]
where the exterior is taken in $\Z^d$ and the fields in the intersection are completed. Suppose S given J is Markov of finite range, in the sense that the conditional law inside each cube given J and the exterior depends on the exterior spins only through a layer of fixed width along its boundary. Then
\begin{equation}\label{markov}
 \Pii(S\mid J)=\G .
\end{equation}
For the inclusion from left to right, erase each spin independently with probability $1/2$ and report the surviving spins with their locations. This channel determines finite input laws, since a block survives intact with positive probability independent of the signal. By Theorem~\ref{preserve}, any event in the relative Pinsker factor can be read from J and the reports. Condition on erasure of a whole fixed cube. The law of $(J,S)$ is unchanged and the event is now read from J, the exterior spins and independent exterior erasures. Integrating out those erasures proves exterior measurability. This direction uses no Markov property.

Conversely, let U be an indicator in $\G$. All its translates are measurable outside any fixed finite set with J given. The information between $U_{\Lambda_L}$ and $S_{\Lambda_L}$ given J is at most the entropy of the exterior layer by the Markov property, hence $O(L^{d-1})$. Also
\[
 V_L^{-1}H(U_{\Lambda_L}\mid J,S_{\Lambda_L})\longrightarrow 0
\]
by using the local spins in a fixed radius around interior sites and then letting the radius grow. Adding the two estimates proves \eqref{markov}.

If X is a translated finite-valued function of $(J,S)$, the projection of $X_0$ on $\G$ equals that on $\Pii(X\mid J)$. Indeed $\Pii(X\mid J)\subset\G$ by \eqref{markov}. In the other direction, for each event in $\G$ its indicator projected onto $(J,X)$ is measurable in $\Pii(X\mid J)$ by the first fact in the proof of Theorem~\ref{preserve}. Testing $X_0$ and its projection against those indicators gives the assertion.

\subsection{Application to the Edwards--Anderson model}

Take iid nearest-neighbor couplings $J_e$ on $\Z^d$ with a common even log-concave density, no external field and fixed $0<\beta<\infty$. The spins take values $\pm1$. Put $X_e=S_xS_y$ on $e=xy$. On $\Lambda_L$ the free measure has probabilities proportional to $\exp(\beta\sum_{e\in E_L}J_e X_e)$ over its internal edges $E_L$. Use also the stationary law $\nu$ of J and a Gibbs sample, unique by \cite[Theorem~1]{stationary}. The Gibbs specification imposes the corresponding conditional probabilities in each finite region given J and the exterior spins, including all bonds meeting the region. Write $e_i$ for the edge from zero in positive direction i, and put
\[
 q_*=\sum_{i=1}^d\E_\nu\left[\E_\nu[X_{e_i}\mid\G]^2\right].
\]

\begin{theorem}\label{free}
At fixed J let $p_L$ be the law of the internal bond products under the free measure or under the restriction of the stationary spin law given J. For each $h\ge0$ and for $F=T,2D$ separately,
\[
 \Phi_F(h)=\lim_{L\to\infty} V_L^{-1}\E F_{p_L}(h)
\]
exists and is the same for both ensembles. Each $\Phi_F$ has right derivative $q_*$ at zero.

For standard Gaussian couplings, centering the bond vector at its conditional mean in the free box replaces each limit by $\Phi_F(h)-hq$, where
\[
 q=d-\beta^{-1}\sum_{i=1}^d\E_\nu[J_{e_i}X_{e_i}].
\]
In particular the two centered right slopes are $q_*-q$.
\end{theorem}

We first give the finite-law comparisons used to transfer the limits. All are at fixed h. For a finite mixture $p=\sum_z p(z)\mu_z$ with mixing variable Z,
\begin{equation}\label{pins}
 0\le\sum_z p(z) F_{\mu_z}(h)-F_p(h)\le 2H(Z).
\end{equation}
For T convexity follows from \eqref{hess} and continuity on faces. For the other inequality couple using the same label on both sides and use the optimal coupling within that label. The information between the two enlarged copies is $H(Z)$ plus the average conditional information. Dropping the labels cannot increase it. For $2D$ the difference in \eqref{pins} is twice the information between the label and the report.

Both functionals add on products. For T, the divergence of a trial coupling from the independent reference is at least the sum of the divergences of its block marginals from their respective references. The product of optimizers attains the reverse bound. For $2D$ this is additivity of relative entropy. Finally, adjoining k sign coordinates changes either value by at most hk. For T, dropping coordinates lowers the information penalty and loses at most hk in reward. Conversely, lift a coupling using the two conditional laws of the extra coordinates independently. This leaves the information unchanged and loses at most hk. For $2D$ use the chain rule and bound each additional conditional divergence by $h/2$ by convexity over the sign.

\begin{proof}[Proof of Theorem~\ref{free}]
Group all outgoing bonds into one vector per site in the stationary system. Dropping the outgoing bonds crossing the box costs $O_d(h L^{d-1})$. Theorem~\ref{slope} and \eqref{markov} with the projection observation following it now give the stationary limits and slopes.

Fix R and place cubes of side R on a grid of step $R+1$, keeping only cubes for which all exterior neighbors lie in $\Lambda_L$. The omitted sites number at most $C_d V_L(1/R+R/L)$ for $L\ge2R$, counting the separating layers and boundary strips. Every edge outside the retained cube interiors touches an omitted site. Drop those edges, then condition on all omitted spins. By \eqref{pins} the second change costs at most twice the number of omitted sites times $\log 2$. Given these spins and J, the retained cubes are independent with the pinned Gibbs laws. This holds also in the stationary restriction by first conditioning on the full complement of the retained cubes and then integrating away spins outside $\Lambda_L$.

Let $f_R(J,S)$ be the value of F for an R-cube with the observed neighboring spins as pins, using only internal bond products as the vector. It is bounded for fixed R,h and continuous in the finite set of couplings involved. Average the comparison over all $(R+1)^d$ offsets. Every admissible anchor occurs once. Thus the original expectation divided by volume differs from
\[
 \frac{1}{(R+1)^d V_L}\sum_{x\text{ admissible}}\E f_R(\theta_x J,\theta_x S)
\]
by at most $C_d(1+h)(1/R+R/L)$, where $\theta_x$ places the anchor at zero.

For either ensemble the displayed expression tends to $\E_\nu f_R/(R+1)^d$ at fixed R. For the free ensemble, root uniformly in the box and extend the disorder with independent couplings and the spins arbitrarily outside it. The laws are tight since the disorder marginal is fixed and spins take finitely many values. Any weak limit is stationary by the vanishing boundary fraction. Each conditional Gibbs identity on cylinder tests passes to the limit by continuity of the finite conditional probabilities and the vanishing probability of meeting the boundary. A monotone class argument gives the specification. Stationary uniqueness therefore identifies the limit, and excluding inadmissible anchors changes the average by a vanishing amount. Sending R to infinity proves agreement.

Centering subtracts h times the squared norm of the conditional mean for both functionals, by the translation formulas used in Section~2. With $m_e$ the mean bond product in a free box, Gaussian integration by parts gives $\E[J_e X_e]=\beta\E[1-m_e^2]$. Summing, dividing by volume and using rooted convergence and uniform integrability gives the claimed q.
\end{proof}

\subsection{A necessary condition for site order}

For free Gaussian squares consider two independent spin samples at the same J and let $R_L^{\rm site}=V_L^{-1}\sum_x S_x^1 S_x^2$. If $\limsup_L\E (R_L^{\rm site})^2>0$, either centered function $\Psi(h)=\Phi_F(h)-hq$ satisfies
\begin{equation}\label{site}
 \lim_{h\downarrow0}\frac{\Psi(h)}{h^2(\log(1/h))^3}=+\infty,\qquad
 \int_0^{1/256}\sqrt{\frac{\log(1/h)}{\Psi(h)}}\,dh<\infty .
\end{equation}
Indeed for $F=2D$, \eqref{area} gives $\Psi(h)=\int_0^h(M(t)-q)\,dt$ for the stationary outgoing bond vector. By \cite[Theorem~3 and Corollary~4]{mixing}, $M(t)\ge q$ and under the indicated site hypothesis,
\[
 \frac{M(t)-q}{t(\log(1/t))^3}\longrightarrow\infty,\qquad
 \int_0^{1/256}\sqrt{\frac{\log(1/t)}{t(M(t)-q)}}\,dt<\infty.
\]
The function M is nondecreasing by observation through increasing times. Thus $\Psi(h)\ge h(M(h/2)-q)/2$, giving both assertions by substitution. For T the lower bound in \eqref{sand} transfers them. The two centered functions also satisfy $\Psi_{2D}(h)\le\Psi_T(h)\le\Psi_{2D}(2h)/2$. In particular their small-signal upper bounds at the scale in \eqref{site} on some sequence are equivalent after a rescaling. Whether such a sequence exists at low temperature remains open.

\end{document}